\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\hypersetup{pdftitle={An infrared bound for plaquettes in lattice gauge theory at every coupling},pdfauthor={Reperta Laboratory, Jehu Lara}}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{prop}[thm]{Proposition}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\title{An infrared bound for plaquettes\\ in lattice gauge theory at every coupling}
\author{Reperta Laboratory \and Jehu Lara}
\date{28 December 2026\\[2pt]{\small Version 1.1 (version 1.0: 27 December 2026)}}
\begin{document}
\maketitle
\begin{abstract}
Consider lattice gauge theory with the Wilson action and gauge group $SU(2)$ or $U(1)$ on a periodic lattice of dimension $d\ge3$ with sides at least $4$. We show that for every coupling $\beta>0$ the momentum-space covariance of the plaquettes of one orientation satisfies $S(q)\le C/\max_j\sin^2(q_j/2)$ for all $q\ne0$, where $C$ depends on $\beta$ and $d$ and not on the sides. The directions $j$ include the two directions of the plaquette. Three consequences follow. At a fixed time the bound becomes $2C/\max_j|\sin(k_j/2)|$. A combination of spatial plaquettes whose spatial momenta stay away from zero is not a slow mode of the transfer matrix, uniformly in the volume. In infinite-volume limits the spectral measure of the plaquette field is a point mass at zero momentum plus a density with the same bound. Bounds of this kind are not new, and version 1.0 of this note failed to say so. For $SU(2)$ in four dimensions, in infinite volume and for $\beta\ge1$, Boiko published one in November 2026, in all directions, for another function of the plaquette and with a constant that does not depend on $\beta$; combined with a second bound of his it gives one for the plaquette energy. The method goes back to Borgs and Seiler, who used it in 1983 for Polyakov loops. For $SU(2)$ in three dimensions Yates bounded, on 22 December 2026, the equal-time covariance at spatial momenta with both components nonzero and its drop after one time step; for infinite-volume states with diagonal reflection positivity he also proved a bound of the energy from below by the momentum, which there implies more than our statement on slow modes. What remains here are explicit constants, finite lattices with even or odd sides, $U(1)$, other dimensions and small $\beta$, and the statement on slow modes for periodic lattices, without that condition. The bound says nothing at zero momentum, it holds for $U(1)$ as well, and it does not give a mass gap. The constant is explicit and very large.
\end{abstract}

\medskip
\noindent\fbox{\parbox{0.965\textwidth}{\small\textbf{How this was written and checked.} The statements, proofs, program and text were produced by AI systems under the direction of the second author. A session of OpenAI Codex wrote the first proof of the main step (Section 3) for $SU(2)$ at one coupling, and other sessions of it a version of Section 4. A session of Anthropic Claude checked that proof line by line, found no gap in this part, rewrote it for all $\beta$ and for $U(1)$, and added Lemma \ref{bessel}, Theorem \ref{slow} in its present form and Corollary \ref{limit}. These additions have been checked only by the system that wrote them. \textbf{No person has checked the proofs.} They are not formalized in this version; Lean files written after version 1.0, for $SU(2)$ only and not included here, prove the bound of Theorem \ref{main} for each direction $j$, with $1$ in place of $1/N$ in $C_\perp$. \emph{Version 1.1 corrects the account of earlier work: the abstract, the last paragraph of Section 1, the last item of Section 6, Section 7, this box and the references. The theorems and proofs are those of version 1.0.}}}

\section{Setting and results}
Let $G$ be $U(1)$ or $SU(2)$. We regard $G$ as the unit sphere of $\R^N$, with $N=2$ or $N=4$, and write $u\cdot v$ for the scalar product of $\R^N$, so that $u\cdot v$ is $\operatorname{Re}(u\bar v)$ or $\frac12\Tr(uv^{-1})$. Let $\Lambda=\prod_{i=1}^d\Z/n_i\Z$ with $d\ge3$ and all $n_i\ge4$. For a plaquette $p$ let $x_p$ be the real part, respectively half the trace, of the product of its four links. The Wilson measure is
\[ Z^{-1}\exp\Big(\beta\sum_px_p\Big)\prod_{\text{links}}dU,\qquad \beta>0. \]
For an orientation $\mu\nu$ let $x_{\mu\nu}(y)$ be the plaquette with base point $y$, and for $q$ in the dual lattice, $q_i\in\frac{2\pi}{n_i}\Z$, let
\[ S_{\mu\nu}(q)=\frac1{|\Lambda|}\,\E\Big|\sum_{y\in\Lambda}e^{iq\cdot y}\big(x_{\mu\nu}(y)-\E x_{\mu\nu}\big)\Big|^2 . \]
Put $\kappa=d-2$ and
\begin{align*}
C_\parallel&=\frac12\Big[\frac{(1+N/\beta)^4-1}{N}+\frac4\beta\Big],\\
C_\perp&=\frac{6d-11}{2}\Big[\Big(\frac{8\kappa}\beta+16\kappa^2\Big)e^{2\kappa\beta}+8\kappa^2e^{4\kappa\beta}\Big]+\frac1N,\qquad C=\max(C_\parallel,C_\perp).
\end{align*}

\begin{thm}\label{main}
For all $\beta>0$, all sides $n_i\ge4$, all orientations and all $q\ne0$,
\[ S_{\mu\nu}(q)\le\frac{C}{\max_j\sin^2(q_j/2)} . \]
\end{thm}

For a direction $j$ outside the plane of the plaquette the factor $C_\parallel$ suffices; for $SU(2)$ at $\beta=2.2$ it is less than $8.7$. For the two directions of the plaquette the proof needs $C_\perp$, which for $d=4$ and $\beta=2.2$ is about $9\cdot10^9$. With such a constant the theorem is a statement about growing volumes and has no numerical use: trivially $S_{\mu\nu}(q)\le|\Lambda|$. We made no attempt to optimise it.

Now let direction $d$ be time, let its period tend to infinity, and let the other sides stay fixed. Let $P$ be the transfer matrix normalised to have top eigenvalue one; it is a positive contraction on gauge-invariant functions $F$ of the links of one time slice, with the scalar product of the slice marginal, and $\langle F,P^tF\rangle=\Cov(F_0,F_t)$ for centred $F$. For a spatial momentum $k$ put $\sigma(k)=\max_j|\sin(k_j/2)|$ and let $S^{\rm slice}(k)$ be the analogue of $S$ for spatial plaquettes in one slice.

\begin{thm}\label{slice}
$S^{\rm slice}_{\mu\nu}(k)\le 2C/\sigma(k)$ for all $k\ne0$ and all spatial orientations.
\end{thm}

\begin{thm}\label{slow}
There is $c>0$, depending only on $\beta$ and $d$, with this property. Let $0<r\le1$ and let $F=\sum_pa_p(x_p-\E x_p)\neq0$ be a real combination of spatial plaquettes of one slice such that, for each orientation, the Fourier transform of $a$ vanishes unless $\sigma(k)\ge r$. Then
\begin{enumerate}
\item $\langle F,PF\rangle\le(1-cr)\langle F,F\rangle$;
\item for $m>0$ the part of $\langle F,F\rangle$ carried by the spectral subspace of $P$ for $[e^{-m},1]$ is at most $c^{-1}r^{-2}m\,\langle F,F\rangle$.
\end{enumerate}
\end{thm}

So slow modes made of plaquettes, if there are any, have to gather at spatial momentum zero. For instance, if on a slice with all sides $L$ only the zero mode is removed, then (1) holds with $r=\sin(\pi/L)$. This bound tends to zero, so it does not exclude slow modes with momenta that tend to zero.

\begin{cor}\label{limit}
Consider a weak limit of the measures along tori whose sides all tend to infinity, and let $\rho$ be the measure on $(-\pi,\pi]^d$ with $\Cov(x_{\mu\nu}(0),x_{\mu\nu}(y))=\int e^{iq\cdot y}d\rho(q)$ in the limit state. Then $\rho=a\,\delta_0+g\,dq$ with $a\ge0$ and $0\le g(q)\le(2\pi)^{-d}C/\max_j\sin^2(q_j/2)$. If $d=4$, then for every finite set $A$ of $m$ sites
\[ 0\le\Var\Big(\frac1m\sum_{y\in A}x_{\mu\nu}(y)\Big)-a\le\frac{11\,C}{\sqrt m}, \]
\end{cor}

For $SU(2)$, $d=4$, $\beta\ge1$ and tori with even sides, both claims of Corollary \ref{limit} follow, with constants that are not given as numbers, from the bounds of Boiko \cite{boiko}; see Section \ref{earlier}. For $SU(2)$ and $d=3$, part (1) of Theorem \ref{slow} follows, with another dependence on the momenta, from the bounds of Yates \cite{yatesband} for combinations whose momenta stay away from both axes, on square slices of even side at least $8$. In the same theory in infinite volume, for states that are reflection positive in diagonal planes, a stronger form of Theorem \ref{slow} follows from his second paper \cite{yatesloop}; see Section \ref{earlier}.

\section{The multipliers}
Let $K_\beta$ be the operator on $L^2(G)$ with kernel $e^{\beta u\cdot v}$. It acts on spherical harmonics of degree $l\ge0$ as a number $\lambda_l(\beta)>0$, and up to a factor that depends on neither $l$ nor $\beta$ it is $\beta^{-\nu_0}I_{l+\nu_0}(\beta)$ with $\nu_0=N/2-1$ and $I$ the modified Bessel function. Put $m_l=\partial_\beta\log\lambda_l$.

\begin{lem}\label{bessel}
$0\le m_{l+1}-m_l\le1/\beta$ and $\partial_\beta m_l\le1/N$ for all $l\ge0$ and $\beta>0$.
\end{lem}
\begin{proof}
Let $A_\nu=I_{\nu+1}/I_\nu$ for $\nu\ge0$. From $I_\nu'=I_{\nu+1}+(\nu/\beta)I_\nu$ we get $m_l=l/\beta+A_{l+\nu_0}(\beta)$ and
\[ m_{l+1}-m_l=\partial_\beta\log I_{l+1+\nu_0}-\partial_\beta\log I_{l+\nu_0}=A_\nu'/A_\nu,\qquad \nu=l+\nu_0 . \]
Since $I_\nu(\beta)$ is proportional to $\beta^\nu\int_{-1}^1e^{\beta t}(1-t^2)^{\nu-1/2}dt$, the number $A_\nu$ is the mean of $t$ for the probability density proportional to $e^{\beta t}(1-t^2)^{\nu-1/2}$, and $A'_\nu$ is its variance. So $A'_\nu>0$. By the power series,
\[ \frac{A_\nu(\beta)}\beta=\frac12\,\frac{\sum_r w_r/(r+\nu+1)}{\sum_rw_r},\qquad w_r=\frac{(\beta/2)^{2r}}{r!\,\Gamma(r+\nu+1)} . \]
When $\beta$ grows, the weights move to larger $r$ in the order of likelihood ratios, so $A_\nu/\beta$ decreases. Hence $A'_\nu\le A_\nu/\beta\le1/(2\nu+2)$. This gives the first claim. For the second, $\partial_\beta m_l=-l/\beta^2+A'_{l+\nu_0}\le1/(2\nu_0+2)=1/N$.
\end{proof}

The derivative $\partial_\beta m_l$ is not bounded below uniformly in $l$. Only the upper bound will be used.

\section{Plaquettes that cross the strip}
Let direction $1$ be one of the two directions of the plaquettes, $n=n_1$, and let $\Sigma$ be a section $y_1=\text{const}$. Let $\mathcal E$ be the set of links of $\Sigma$ and
\[ w=\exp\Big(\tfrac\beta2\sum_{p\subset\Sigma}x_p\Big),\qquad K=\bigotimes_{e\in\mathcal E}K_\beta,\qquad T=wKw, \]
all acting on $L^2(G^{\mathcal E})$, where $w$ also denotes multiplication by $w$. Gauge transformations of $\Sigma$ act unitarily, they commute with $w$ and with $K$, and we restrict all traces to the subspace of invariant functions.

A plaquette between the sections $t$ and $t+1$ equals $u_e\cdot(g_av_eg_b^{-1})$, where $u_e,v_e$ are parallel links in the two sections and $g_a,g_b$ are links of direction $1$. Integrating over the links of direction $1$ gives the projection to invariant functions. So $Z=\Tr T^n$. Fix real numbers $b_e$, let $H=\sum_eb_e^2$, and let $M_t$ be the sum over $e$ of $b_e$ times the plaquette between $t$ and $t+1$ at $e$.

\paragraph{Insertions.} Let $B_e$ and $E_e$ be the operators that act on the harmonics of degree $l$ in the variable $e$ as $m_l$ and $\partial_\beta m_l$. Let $B=\sum b_eB_e$ and $E=\sum b_e^2E_e$. They commute with $K$ and with gauge transformations. If in one strip $\beta$ is replaced by $\beta+sb_e$ at each $e$, the first and second derivatives of $K$ at $s=0$ are $KB$ and $K(B^2+E)$. These derivatives insert $M_t$ and $M_t^2$. Let $Q=wK^{1/2}$ and $R=Q^*Q=K^{1/2}w^2K^{1/2}$, so $T=QQ^*$. By cyclicity of the trace,
\begin{equation}\label{ins}
c_s:=\E[M_0M_s]=d_s+\delta_{s,0}\,\frac{\Tr(ER^n)}{\Tr R^n},\qquad d_s=\frac{\Tr(BR^sBR^{n-s})}{\Tr R^n},\qquad 0\le s<n .
\end{equation}
The operator $B$ is unbounded, but the $\lambda_l$ decay factorially, $K^{1/2}$ maps $L^2$ to smooth functions, and $w^{\pm1}$ and $B$ preserve smooth functions. So all products below are trace class or are applied to smooth functions. By Lemma \ref{bessel}, $\Tr(ER^n)\le\frac HN\Tr R^n$.

\begin{prop}\label{comm}
$d_0-d_1\le\frac12C_0H$ with $C_0=(6d-11)\big[(8\kappa/\beta+16\kappa^2)e^{2\kappa\beta}+8\kappa^2e^{4\kappa\beta}\big]$.
\end{prop}
\begin{proof}
Cyclicity gives $2(d_0-d_1)\Tr R^n=\Tr\big([B,[B,R]]R^{n-1}\big)$. Since $B$ commutes with $K$,
\[ [B,[B,R]]=K^{1/2}[B,[B,w^2]]K^{1/2}. \]
Let $A=w^{-1}Bw$ on smooth functions, with formal adjoint $A^*=wBw^{-1}$. Then
\[ w^{-1}[B,[B,w^2]]w^{-1}=A^2+(A^*)^2-2AA^*=(A-A^*)^2+[A^*,A]. \]
We will see that $A-A^*$ is bounded. It is anti-self-adjoint, so its square is $\le0$. Hence $[B,[B,R]]\le Q^*[A^*,A]Q$, and it suffices to show
\begin{equation}\label{local}
\|[A^*,A]\|\le C_0H .
\end{equation}

Write $A=\sum b_eA_e$ and $A_e=w^{-1}B_ew=B_e+L_e$. Let $f_e=\frac\beta2\sum x_p$ over the plaquettes $p\subset\Sigma$ that contain $e$. There are $2\kappa$ of them, so $\|f_e\|\le\kappa\beta$. The rest of $w$ commutes with $B_e$, so $L_e=e^{-f_e}[B_e,e^{f_e}]$.

If $e\in p$, then $x_p$ is linear in the coordinates of $u_e$, so multiplication by $x_p$ maps degree $l$ in $e$ to degrees $l\pm1$. In the commutator with $B_e$ the part that raises the degree is multiplied by $m_{l+1}-m_l$ and the part that lowers it by $m_{l-1}-m_l$. Each part maps different degrees to orthogonal spaces, so by Lemma \ref{bessel} each has norm at most $1/\beta$. This gives, for $e,g\in p$,
\[ \|[B_e,x_p]\|\le\frac2\beta,\qquad \|[B_g,[B_e,x_p]]\|\le\frac4{\beta^2}, \]
where for $g\ne e$ one separates the four combinations of raising and lowering, and for $g=e$ there are two parts. If $e\notin p$, the commutator is zero. Therefore
\[ \|[B_g,f_e]\|\le2\kappa,\qquad \|[B_g,[B_e,f_e]]\|\le4\kappa/\beta . \]
Expanding the exponentials and summing the norms of all positions of the commutators,
\[ \|[B_g,e^{\pm f_e}]\|\le2\kappa e^{\kappa\beta},\qquad \|[B_g,[B_e,e^{f_e}]]\|\le(4\kappa/\beta+4\kappa^2)e^{\kappa\beta}, \]
and hence
\[ \|L_e\|\le D:=2\kappa e^{2\kappa\beta},\qquad \|[B_g,L_e]\|\le G:=(4\kappa/\beta+8\kappa^2)e^{2\kappa\beta}. \]
In particular $A-A^*=\sum b_e(L_e-L_e^*)$ is bounded. Since the $B_e$ commute with each other,
\[ [A_e^*,A_g]=[B_e,L_g]+[L_e^*,B_g]+[L_e^*,L_g],\qquad \|[A_e^*,A_g]\|\le2G+2D^2 . \]
If no plaquette of $\Sigma$ contains both $e$ and $g$, then $B_e$ commutes with $f_g$ and $B_g$ with $f_e$, so $[A_e^*,A_g]=0$. For given $e$ there are at most $1+3\cdot2\kappa=6d-11$ links $g$ left. With $2|b_eb_g|\le b_e^2+b_g^2$ we get \eqref{local} with $C_0=(6d-11)(2G+2D^2)$.
\end{proof}

\paragraph{Fourier transform.} Let $h_s=2d_s-d_{s-1}-d_{s+1}$ with indices modulo $n$. In a basis of eigenvectors of $R$, with eigenvalues $\rho_i>0$, for $1\le s\le n-1$
\[ -h_s\Tr R^n=\sum_{i,j}|B_{ij}|^2\rho_i^{s-1}\rho_j^{n-s-1}(\rho_i-\rho_j)^2\ge0 . \]
Also $d_{n-s}=d_s$, $h_0=2(d_0-d_1)$ and $\sum_sh_s=0$, so $\sum_s|h_s|=4(d_0-d_1)$. For $\theta\in\frac{2\pi}n\Z$,
\begin{equation}\label{fourier}
4\sin^2(\theta/2)\sum_se^{i\theta s}d_s=\sum_se^{i\theta s}h_s\le4(d_0-d_1).
\end{equation}
With \eqref{ins} and Proposition \ref{comm},
\begin{equation}\label{perp}
\sin^2(\theta/2)\sum_se^{i\theta s}c_s\le\Big(\frac{C_0}2+\frac1N\Big)H=C_\perp H .
\end{equation}
For complex $b_e$ consider the matrix $\hat c_{eg}(\theta)=\sum_se^{i\theta s}\E[M^{(e)}_0M^{(g)}_s]$, with $M^{(e)}$ the insertion at $e$ alone. All kernels are real and symmetric, so transposing the trace shows $\E[M_0^{(e)}M_s^{(g)}]=\E[M_0^{(e)}M_{n-s}^{(g)}]=\E[M_0^{(g)}M_s^{(e)}]$. Hence the matrix is real and symmetric, the forms of the real and the imaginary part of $b$ add up, and \eqref{perp} holds with $H=\sum|b_e|^2$.

\section{Plaquettes inside the section}
Now let direction $1$ be outside the plane of the plaquettes. Let $F=\sum a_px_p$ be a real combination of plaquettes of one orientation in $\Sigma$, $H=\sum a_p^2$, $c_s=\E[F_0F_s]$, where $F_s$ is $F$ in section $s$. Then $c_s=\Tr(FT^sFT^{n-s})/\Tr T^n$, and the argument for \eqref{fourier} applies with $T$ in place of $R$ and no contact term:
\begin{equation}\label{fourier2}
\sin^2(\theta/2)\sum_se^{i\theta s}c_s\le c_0-c_1 .
\end{equation}

\begin{prop}\label{gram}
$c_0-c_1\le C_\parallel H$.
\end{prop}
\begin{proof}
All functions here are gauge invariant, so in the first step the projection can be moved into the other $n-1$ steps. Two neighbouring sections then have the density
\[ w(u)w(v)\,e^{\beta u\cdot v}\,G(v,u)/\Tr T^n,\qquad u\cdot v=\sum_eu_e\cdot v_e, \]
where $G$ is the kernel of $T^{n-1}$ with the projection and is positive semidefinite. Both marginals are the law of a section, and $2(c_0-c_1)=\E|F(u)-F(v)|^2$.

Extend $F$ to a polynomial on $(\R^N)^{\mathcal E}$, linear in each link. Let $\Phi(u)$ be the vector with components $(\beta^{|\alpha|}/\alpha!)^{1/2}u^\alpha$ over all multi-indices, so that $\langle\Phi(u),\Phi(v)\rangle=e^{\beta u\cdot v}$, and let $\Psi(u)=F(\beta^{-1}\partial_u)\Phi(u)$. Then
\begin{align*}
\langle\Psi(u),\Phi(v)\rangle&=F(v)e^{\beta u\cdot v},\\
\langle\Psi(u),\Psi(v)\rangle&=e^{\beta u\cdot v}\sum_{\alpha\ge0}\frac{\beta^{-|\alpha|}}{\alpha!}\partial^\alpha F(u)\,\partial^\alpha F(v);
\end{align*}
the second line is Leibniz' rule for $F(\beta^{-1}\partial_v)$ applied to $F(v)e^{\beta u\cdot v}$. For $V(u)=F(u)\Phi(u)-\Psi(u)$ this gives
\[ \langle V(u),V(v)\rangle=e^{\beta u\cdot v}\Big[-(F(u)-F(v))^2+\sum_{\alpha\ne0}\frac{\beta^{-|\alpha|}}{\alpha!}\partial^\alpha F(u)\,\partial^\alpha F(v)\Big]. \]
The integral of $\langle V(u),V(v)\rangle$ against $w(u)w(v)G(v,u)$ is nonnegative, because $G$ is positive semidefinite. By Cauchy--Schwarz and equality of the marginals,
\[ 2(c_0-c_1)\le\sum_{\alpha\ne0}\frac{\beta^{-|\alpha|}}{\alpha!}\,\E|\partial^\alpha F(u)|^2 . \]
Only $\alpha$ with at most one coordinate in each link contribute. For a set $\tau$ of $k$ links of one plaquette $p$, the squares of the derivatives of $x_p$, one coordinate for each link of $\tau$, add up to $N^{k-1}$: fix the coordinates in all links of $\tau$ but one; the sum over the last is the squared length of a unit vector. For $k\ge2$ a set $\tau$ lies in at most one plaquette of the given orientation. For $k=1$ a link lies in two of them, which costs a factor $2$. Hence
\[ 2(c_0-c_1)\le H\Big[\frac{2\cdot4}\beta+\sum_{k=2}^4\binom4k\frac{N^{k-1}}{\beta^k}\Big]=2C_\parallel H.\qedhere \]
\end{proof}

As before, \eqref{fourier2} and Proposition \ref{gram} extend to complex $a_p$.

\begin{proof}[Proof of Theorem \ref{main}]
Let $q\ne0$ and let $j$ maximise $\sin^2(q_j/2)$. Name this direction $1$. Take $b_e$ or $a_p$ to be $|\Sigma|^{-1/2}$ times the phase $e^{i\sum_{i\ne1}q_iy_i}$ at the base point $y$, so $H=1$. Then $\sum_se^{iq_1s}\,\E[\,\overline{M_0}M_s]=S_{\mu\nu}(q)$; here $q_1\ne0$, because $q\ne0$ and direction $1$ maximises $\sin^2(q_i/2)$, so the means of the $M_s$ drop out. Use \eqref{perp} if direction $1$ lies in the plane of the plaquette and \eqref{fourier2} with Proposition \ref{gram} otherwise.
\end{proof}

\section{One time slice and slow modes}
\begin{proof}[Proof of Theorem \ref{slice}]
For time period $n_d$ the quantity for one slice is the average of $S_{\mu\nu}(k,\omega)$ over the $n_d$ frequencies $\omega$. By Theorem \ref{main} it is at most the average of $C/\max(\sigma^2,\sin^2(\omega/2))$. For fixed spatial sides the top eigenvalue of the transfer matrix in time is simple, since its kernel is strictly positive. So the slice marginals converge as $n_d\to\infty$. With $|\sin(\omega/2)|\ge|\omega|/\pi$ on $[-\pi,\pi]$, splitting the integral at $|\omega|=\pi\sigma$,
\[ S^{\rm slice}_{\mu\nu}(k)\le\frac C{2\pi}\Big[\frac{2\pi\sigma}{\sigma^2}+2\int_{\pi\sigma}^\pi\frac{\pi^2}{\omega^2}d\omega\Big]=C\Big(\frac2\sigma-1\Big).\qedhere \]
\end{proof}

\begin{lem}\label{lower}
Let $F=\sum_pa_p(x_p-\E x_p)$ be a real combination of spatial plaquettes of one slice, $\mathcal A=\sum a_p^2$, $\nu=6d-11$ and $c_1=N^{-1}e^{-4\beta(d-1)\nu}$. Then $\|F\|^2-\|PF\|^2\ge4c_1\mathcal A/\nu$.
\end{lem}
\begin{proof}
Given all links at times up to $t-1$, the conditional mean of $F_t$ is $(PF)$ evaluated in slice $t-1$. So $\|F\|^2-\|PF\|^2$ is the mean conditional variance of $F_t$ given the links up to time $t-1$. It does not increase if we condition on more links. Join two spatial links of slice $t$ if a spatial plaquette contains both. Every link has at most $\nu-1$ neighbours, so the links can be coloured with $\nu$ colours, and for one colour class $J$
\[ \sum_{e\in J}\sum_{p\ni e}a_p^2\ge\frac1\nu\sum_e\sum_{p\ni e}a_p^2=\frac{4\mathcal A}\nu . \]
Condition on all links except those of $J$. These are then independent, and $F_t$ is a constant plus $\sum_{e\in J}u_e\cdot g_e$ with $g_e=\sum_{p\ni e}a_ps_{p,e}$, where $s_{p,e}\in G$ is the product of the other three links of $p$, suitably ordered and inverted. A link lies in $2(d-1)$ plaquettes, so the conditional density of $u_e$ with respect to Haar measure is at least $e^{-4\beta(d-1)}$, and the conditional variance of $u_e\cdot g_e$ is at least $e^{-4\beta(d-1)}|g_e|^2/N$. The $3\cdot2(d-2)$ other links of the plaquettes $p\ni e$ in the slice are distinct and touch at most $12(d-1)(d-2)$ plaquettes. So their joint conditional density given all remaining links is at least $e^{-24\beta(d-1)(d-2)}$. Under Haar measure the $s_{p,e}$ for different $p$ are independent with mean zero and length one, so $\E|g_e|^2\ge e^{-24\beta(d-1)(d-2)}\sum_{p\ni e}a_p^2$. The two exponents add up to $4\beta(d-1)(6d-11)$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{slow}]
Let $\omega_d=(d-1)(d-2)/2$ be the number of spatial orientations. By Theorem \ref{slice}, Parseval's identity and Cauchy--Schwarz over orientations, $\|F\|^2\le2\omega_dC\mathcal A/r$. Since $\langle F,PF\rangle\le\frac12(\|F\|^2+\|PF\|^2)$, Lemma \ref{lower} gives
\[ \|F\|^2-\langle F,PF\rangle\ge\frac{2c_1\mathcal A}\nu\ge\frac{c_1r}{\nu\omega_dC}\|F\|^2, \]
which is (1).

For (2), Theorem \ref{main} at momenta $(k,0)$ with $k\ne0$ bounds the sum over all time separations on the torus by $\omega_dC\mathcal A/r^2$. The terms are nonnegative, since they are traces $\Tr(F\,\mathbf T^tF\,\mathbf T^{n_d-t})/\Tr\mathbf T^{n_d}$ with the positive transfer matrix $\mathbf T$ in time. Letting $n_d\to\infty$, Fatou's lemma gives
\[ \int\frac{1+s}{1-s}\,d\mu_F(s)=\sum_{t\in\Z}\langle F,P^{|t|}F\rangle\le\frac{\omega_dC\mathcal A}{r^2}, \]
with $\mu_F$ the spectral measure of $F$ for $P$. On $[e^{-m},1]$ the integrand is at least $\coth(m/2)$, so $\mu_F([e^{-m},1])\le\tanh(m/2)\,\omega_dC\mathcal A/r^2$. By Lemma \ref{lower}, $\mathcal A\le\nu\|F\|^2/(4c_1)$. Both parts hold with $c=c_1/(\nu\omega_dC)$.
\end{proof}

Part (1) concerns $\langle F,PF\rangle/\langle F,F\rangle$ and not the ratios at later times, which may increase to one. Part (2) limits how much of $F$ can sit at low energy.

\begin{proof}[Proof of Corollary \ref{limit}]
On a torus, 
\[ \Cov(x_{\mu\nu}(0),x_{\mu\nu}(y))=\int e^{iq\cdot y}d\rho_\Lambda(q),\qquad \rho_\Lambda=|\Lambda|^{-1}\sum_qS_{\mu\nu}(q)\delta_q, \]
a measure of mass at most one, because $|x_p|\le1$. The $x_p$ are bounded continuous functions, so the covariances converge and $\rho_\Lambda\to\rho$ weakly on the dual torus. For a nonnegative continuous function $\varphi$ that vanishes near $0$, Theorem \ref{main} and convergence of Riemann sums give $\int\varphi\,d\rho\le(2\pi)^{-d}\int\varphi(q)\,C/\max_j\sin^2(q_j/2)\,dq$. This is the first claim. For the second, let $\varphi_A(q)=m^{-1}\sum_{y\in A}e^{iq\cdot y}$. The variance is $\int|\varphi_A|^2d\rho=a+\int|\varphi_A|^2g\,dq$. We have $|\varphi_A|\le1$, $(2\pi)^{-4}\int|\varphi_A|^2dq=1/m$ and $\max_j\sin^2(q_j/2)\ge|q|_\infty^2/\pi^2$. For $h=m^{-1/4}$ the region $|q|_\infty\ge h$ contributes at most $C\pi^2/(h^2m)$, and the region $|q|_\infty<h$ at most
\[ \frac{C\pi^2}{(2\pi)^4}\int_0^h\frac{64s^3}{s^2}\,ds=\frac{2Ch^2}{\pi^2} . \]
The sum is $(\pi^2+2/\pi^2)Cm^{-1/2}\le11Cm^{-1/2}$.
\end{proof}

By the mean ergodic theorem, $a$ is the variance of the part of the plaquette that is invariant under translations. It is zero if the limit state is ergodic under translations.

\section{What the bound does not give}
\begin{enumerate}
\item \emph{Zero momentum.} Theorem \ref{main} is empty at $q=0$. There $S_{\mu\nu}(0)$ is a susceptibility of the kind that enters the specific heat. We do not bound it at any given $\beta$ outside the known strong-coupling region.
\item \emph{No mass gap.} The bound holds for $U(1)$ at every coupling. In four dimensions $U(1)$ theory is known to have a phase without confinement at weak coupling \cite{guth,fs82}, at least for the Villain form of the action, and a massless photon is expected there. So one should not expect an argument that uses only Theorem \ref{main} to prove a gap for $SU(2)$. A proof needs an ingredient that separates the two groups.
\item \emph{Only plaquettes.} We treat combinations of single plaquettes. Loops whose size grows with the volume are not covered.
\item \emph{Fixed $\beta$.} The constant grows like $e^{4(d-2)\beta}$, so the bound is of no use along $\beta\to\infty$ and says nothing about the continuum limit. At least when no component of $q$ is zero, this growth is a defect of our method and not of the correlations: an argument of Yates \cite{yatesband} with second differences in every direction then gives a bound that does not depend on $\beta$, with higher powers of $1/\sin^2(q_i/2)$ in all directions. We do not prove this here.
\end{enumerate}

\section{Earlier work}\label{earlier}
\textbf{Boiko \cite{boiko}} published bounds of the kind of Theorem \ref{main} on 25 November 2026, a month before version 1.0 of this note. We did not know his work, and version 1.0 did not cite it. He treats $SU(2)$ in four dimensions for $\beta\ge1$, in infinite volume: in a state built on cylinders and in every limit of tori with even sides. Write $w_p$ for the plaquette energy, our $x_p$. For $Y_p=3w_p-\beta(1-w_p^2)$, after the translation-invariant part is removed, he shows that the covariance has a density bounded by $C(1+1/\max_i\hat k_i^2)$ with $\hat k_i=2\sin(k_i/2)$ and with one constant $C$ for all $\beta\ge1$ and all directions, those of the plaquette included. For a second function, $R_p=(\beta-\frac32)-\beta w_p+\frac12Y_p$, he has, along each axis $i$ separately, the bound $C\beta^{-2}/\hat k_i^2$ if $i$ is outside the plane of the plaquette and $Ce^{C\beta}(1+\hat k_i^{-2})$ if it is in the plane.

Since $\beta w_p=(\beta-\frac32)+\frac12Y_p-R_p$, the density for $w_p$ is at most $2\beta^{-2}$ times the sum of a quarter of the density for $Y_p$ and the density for $R_p$. This combination is ours. It gives a bound of the form of Theorem \ref{main} for the plaquette energy, in his setting. Outside the plane its constant is of order $\beta^{-2}$, which is better at large $\beta$ than our $C_\parallel$, of order $\beta^{-1}$. In the plane both constants grow exponentially. His mechanism is also closely related to ours: he bounds an inverse form of the transfer operator by a matrix of neighbouring links, with separate contact terms. In particular the multiplier $m_l$ of Section 2 for $SU(2)$, with the same formula and the same integral for the ratio of Bessel functions, is in his Section 4.2, where it moves the insertion of $w_p$ to the neighbouring factors. What we did not find in his text are numbers for the constants, finite lattices, tori with odd sides, $\beta<1$, $U(1)$, dimensions other than four, and Theorems \ref{slice} and \ref{slow}. In his setting the analogue of Theorem \ref{slice} follows from the bound for $w_p$ above, by the integration over the time component in Section 5. The analogue of Theorem \ref{slow} needs in addition a lower bound such as Lemma \ref{lower}, which we did not find in his text. We read the abstract in the public DOI record and the statements of \cite{boiko} in text extracted by a search service, not in the original file, and did not check its proofs.

\textbf{Yates \cite{yatesband}} treats $SU(2)$ in three dimensions at every coupling $\gamma$ (our $\beta$), on square slices of even side at least $8$. For the plaquette at spatial momentum $k$ let $C_0(k)$ and $C_1(k)$ be the covariances at equal times and after one time step. He proves $C_0(k)\le57\,\sin^{-4}(k_1/2)\sin^{-4}(k_2/2)$ if both components of $k$ are nonzero, with a constant that does not depend on the coupling, and $C_0(k)-C_1(k)\ge\frac18e^{-16\gamma}$ for every $k$. The first is a bound of the kind of Theorem \ref{slice}; it is weaker near the axes and says nothing on them, and its constant is better than ours at large $\beta$. The second plays the role of Lemma \ref{lower}, and its proof also uses the conditional variance of single links. Together they give part (1) of Theorem \ref{slow} in his setting for momenta away from both axes. He also shows that a fixed amount of weight stays below a fixed energy, which we do not consider. In \cite{yatesloop} he bounds the weight of square Wilson loops of side $2\le K\le\beta/100$ at low energy, linearly in the energy as in part (2) of Theorem \ref{slow}, for $SU(2)$ in three dimensions and under a condition of diagonal reflection positivity.

The same paper contains a result that is stronger than Theorem \ref{slow} where it applies. In an infinite-volume state that is reflection positive in the planes $x_0=\pm x_i$, every state of energy $E$ and momentum $p$ made by local gauge-invariant functions satisfies $\cosh E+\cos p_i\ge2$, that is, $\sinh(E/2)\ge|\sin(p_i/2)|$, at every coupling; he remarks that the argument applies to every translation-invariant lattice model with a positive transfer matrix and this property. So if $\sigma(k)\ge r$ on the support of $a$, then $F$ has no weight at all at energies below $2\operatorname{arsinh}r$, and part (1) holds with $c=2(\sqrt2-1)$, which depends neither on $\beta$ nor on the observable. He proves the condition for limits along tilted tori, and for limits of cubes if the infinite-volume state is unique. What Theorem \ref{slow} adds is that it needs no such condition and holds on periodic lattices of finite size. We did not know these papers when version 1.0 was written.

For $SU(2)$ in four dimensions Lee \cite{lee} proves that the variance of $\sum_pa_px_p$ over the whole lattice is at least $c(1+\beta)^{-2}\sum_pa_p^2$, with an explicit $c$ that does not depend on the volume. Lemma \ref{lower} bounds a different quantity, the loss in one time step, with a constant that is much worse in $\beta$. Wang \cite{wang} bounds, uniformly in the volume, the decay with the separation of local correlations: for the time difference of the energy at every coupling, and for the energy itself on average over an interval of large couplings. We read these papers in text extracted by a search service, \cite{yatesloop} and \cite{lee} only in part, and did not check their proofs.

We bound the cosine-type observable, the plaquette energy. Bounds for the sine-type observable, the field strength, are older and stronger.

Infrared bounds from reflection positivity are due to Fr\"ohlich, Simon and Spencer \cite{fss}, and their form with a double commutator to Dyson, Lieb and Simon \cite{dls}. Reflection positivity and the transfer matrix for lattice gauge theories are in Osterwalder and Seiler \cite{os}. Brydges, Fr\"ohlich and Seiler \cite{bfs} proved infrared bounds for gauge fields: inserting arbitrary group elements in the plaquettes does not increase the partition function (their Theorem 2.11). For $U(1)$, with plaquette angles $\theta_p$ and real $\tau_p$, this reads $\E\exp\big(\beta\sum_p[\cos(\theta_p+\varepsilon\tau_p)-\cos\theta_p]\big)\le1$, and the order $\varepsilon^2$ gives
\[ \E\Big(\sum_p\tau_p\sin\theta_p\Big)^2\le\frac1\beta\sum_p\tau_p^2\,\E\cos\theta_p . \]
This bounds the field strength at every momentum, zero included. In that expansion $\cos\theta_p$ enters at second order only through its mean, so it does not give Theorem \ref{main}. For the Villain action a Gaussian bound for the curvature, of the same strength, is in \cite{gold}.

Borgs and Seiler \cite{bs} proved infrared bounds for Polyakov loops at nonzero temperature. In their Section III.2 they use the transfer matrix in a spatial direction and the double commutator with an averaged Polyakov loop. \textbf{The method of Sections 3 and 4 is of this kind and we do not claim it as new.} What differs from \cite{bs} is the observable: a plaquette that crosses the strip is not a function of one section. It enters through the logarithmic derivative of the kernel, which is a multiplier in the degree, together with a contact term of indefinite sign that is bounded on one side only. The use of this multiplier for a plaquette is also in \cite{boiko}, as said above. We could read \cite{bs} only in a public transcription with damaged formulas, and through the notes \cite{ern}. According to both, its infrared bounds concern Polyakov loops.

We searched on 27 and 28 December 2026 with general and academic web search, in the Hexagon catalogue and in public code repositories, and for version 1.0 we missed \cite{boiko,yatesband,yatesloop,lee,wang}, which were on Zenodo. For finite lattices with explicit constants we found no statement of Theorem \ref{main}, and none of Theorem \ref{slow} beyond the cases described above. Among recent unpublished notes, \cite{fujo} discusses the standard infrared bounds for gauge fields and concludes that they say nothing about the constant mode; it does not state a bound for plaquettes at nonzero momentum. Eriksson \cite{eri} studies the correlations in time of the plaquette averaged over a slice, that is, at spatial momentum zero, for $SU(N)$ at every coupling, and bounds their sum at strong coupling. This is the case that Theorem \ref{main} leaves out. The search was not exhaustive and we make no claim of priority.

\section{Numerical check of the algebra}
The program \texttt{anc/check.py}, included with the source, tests Lemma \ref{bessel} for both groups at $80$ values of $\beta$ up to $40$ and $30$ degrees. For $U(1)$ and a section of three links and two two-link faces, truncated in the degree, it compares \eqref{ins} with a direct insertion, tests the identity for $(A-A^*)^2+[A^*,A]$, and tests the inequalities \eqref{perp}, \eqref{fourier2} and Propositions \ref{comm} and \ref{gram} with the constants that belong to that section. All tests pass, with a large margin. This checks formulas in one small case. The uniformity in the volume rests on the proofs.


\begin{thebibliography}{99}\small
\bibitem{bfs} D. Brydges, J. Fr\"ohlich, E. Seiler, \emph{On the construction of quantized gauge fields. I. General results}, Ann. Phys. 121 (1979), 227--284. \url{https://doi.org/10.1016/0003-4916(79)90098-8} (read in the 1978 preprint IHES/P/78/237: the end of Section 2, and Section 4 in part)
\bibitem{boiko} O. Boiko, \emph{Infrared Bounds and the Weak-Coupling Curvature Limit in Four-Dimensional $SU(2)$ Wilson Theory}, version 1, 25 November 2026. Preprint, \url{https://doi.org/10.5281/zenodo.24531437} (abstract, and statements in extracted text)
\bibitem{bs} C. Borgs, E. Seiler, \emph{Lattice Yang--Mills theory at nonzero temperature and the confinement problem}, Comm. Math. Phys. 91 (1983), 329--380. \url{https://doi.org/10.1007/BF01208780} (parts of Section III, in a transcription)
\bibitem{dls} F. J. Dyson, E. H. Lieb, B. Simon, \emph{Phase transitions in quantum spin systems with isotropic and nonisotropic interactions}, J. Stat. Phys. 18 (1978), 335--383. \url{https://doi.org/10.1007/BF01106729} (cited for the method; not reread)
\bibitem{eri} L. Eriksson, \emph{Exact non-perturbative bounds for lattice Yang--Mills glueball correlators and plaquette spectral gaps: all-coupling reflection-positivity spectral ceilings, exact 2D $SU(2)$ and $SU(3)$ character-expansion benchmarks, and volume-independent 4D Bakry--Emery concentration}, AIRR preprint ARR-2026-7QJ1HPN56J8JN92P, 30 November 2026. \url{https://airr.science/papers/ARR-2026-7QJ1HPN56J8JN92P} (abstract and definitions)
\bibitem{ern} ernestyalumni, \emph{mathphysics}, note \texttt{YM-R123-borgs-seiler-1983.md}, read 27 December 2026. \url{https://github.com/ernestyalumni/mathphysics} (the parts on infrared bounds)
\bibitem{fs82} J. Fr\"ohlich, T. Spencer, \emph{Massless phases and symmetry restoration in abelian gauge theories and spin systems}, Comm. Math. Phys. 83 (1982), 411--454. \url{https://doi.org/10.1007/BF01213610} (not read; cited for the known phase)
\bibitem{fss} J. Fr\"ohlich, B. Simon, T. Spencer, \emph{Infrared bounds, phase transitions and continuous symmetry breaking}, Comm. Math. Phys. 50 (1976), 79--95. \url{https://doi.org/10.1007/BF01608557} (cited for the method; not reread)
\bibitem{fujo} FujoJTOP, \emph{yang-mills-mass-gap}, \texttt{research/v3/Q1-INFRARED-BOUND.md}, 24 November 2026. \url{https://github.com/FujoJTOP/yang-mills-mass-gap/blob/HEAD/research/v3/Q1-INFRARED-BOUND.md} (read in full)
\bibitem{gold} M. Goldstein, A. Guevara, \emph{Osterwalder--Schrader axioms for scalar QED$_3$ in the Higgs phase}, version 2, November 2026. Preprint, \url{https://hexagonmath.org/2611.00321} (Theorem 3.1 only)
\bibitem{guth} A. H. Guth, \emph{Existence proof of a nonconfining phase in four-dimensional $U(1)$ lattice gauge theory}, Phys. Rev. D 21 (1980), 2291--2307. \url{https://doi.org/10.1103/PhysRevD.21.2291} (not read; cited for the known phase)
\bibitem{os} K. Osterwalder, E. Seiler, \emph{Gauge field theories on a lattice}, Ann. Phys. 110 (1978), 440--471. \url{https://doi.org/10.1016/0003-4916(78)90039-8} (cited for the method; not reread)
\bibitem{lee} B. Lee, \emph{Local plaquette covariance bounds and sharp inverse-quadratic coercivity in four-dimensional $SU(2)$ Wilson gauge theory}, 12 November 2026. Preprint, \url{https://doi.org/10.5281/zenodo.24150424} (statements in extracted text)
\bibitem{wang} H. Wang, \emph{Local Wilson energy correlations at fixed physical separation}, 13 December 2026. Preprint, \url{https://doi.org/10.5281/zenodo.25151192} (extracted text)
\bibitem{yatesband} B. Yates, \emph{A volume-independent energy band for plaquette excitations at every off-axis momentum in $(2+1)$-dimensional $SU(2)$ lattice gauge theory}, 22 December 2026. Preprint, \url{https://doi.org/10.5281/zenodo.25550074} (extracted text)
\bibitem{yatesloop} B. Yates, \emph{Low-energy weight of square Wilson loops and a lattice light cone in three-dimensional $SU(2)$ gauge theory}, 22 December 2026. Preprint, \url{https://doi.org/10.5281/zenodo.25552308} (abstract and statements in extracted text)
\end{thebibliography}
\end{document}